\documentclass[11pt,oneside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[letterpaper,textwidth=6.1in,textheight=9.1in,centering]{geometry}
\usepackage[hidelinks,pdftitle={A quintic family of integer right triangles with equal area plus perimeter}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb{Q}}
\title[Right triangles with equal area plus perimeter]{A quintic family of integer right triangles\\ with equal area plus perimeter}
\author{Zijun Meng}
\date{27 December 2026}
\begin{document}
\begin{abstract}
Let $B(X)$ count the integers up to $X$ that occur as the area plus
perimeter of at least two distinct integer right triangles.
We prove $B(X)\ge 3N$ whenever $27(4N+1)^5\le 4X$, improving the
exponent in Jandhyala's lower bound from $1/10$ to $1/5$.
Our construction has exactly two polynomial representations over
the rationals with positive leading coefficients, up to exchanging
the legs. A third representation with a specified inradius occurs
at exactly eight admissible parameters. We give Lean proofs of the
counting bound and both classifications.
\end{abstract}
\maketitle

\section{The counting problem}

The triangles $(24,70,74)$ and $(36,48,60)$ have areas $840$ and $864$.
Their perimeters are $168$ and $144$, so both sums equal $1008$.
How frequently does this happen?

For a positive integer $A$, let $R(A)$ count triples of positive integers
$(a,b,c)$ satisfying
\[
  a^2+b^2=c^2,\qquad \tfrac12 ab+a+b+c=A,
\]
where we identify $(a,b,c)$ with $(b,a,c)$. Write
$B(X)=\#\{1\le A\le X:R(A)\ge2\}$. Each shared value contributes
one to $B(X)$, regardless of its multiplicity.
Jandhyala \cite[Theorems 1 and 2]{j} proved that almost every attained
value is represented once and that
$B(X)\ge (X/7776)^{1/10}-2$. His lower bound uses two triangles whose
common value is a polynomial of degree ten. We give a quintic identity.

\begin{theorem}\label{thm:main}
For each integer $h\ge3$ with $h\not\equiv2\pmod4$, the value
\begin{equation}\label{eq:A}
 A(h)=\frac34(h-1)h(h+1)(3h-1)(3h-2)
\end{equation}
has $R(A(h))\ge2$. For all nonnegative integers $N,X$,
\[
 27(4N+1)^5\le 4X \quad\Longrightarrow\quad B(X)\ge3N.
\]
In particular, $B(X)\ge \frac34(4X/27)^{1/5}-O(1)$.
\end{theorem}

The two triangles need not exhaust the representations. For instance,
$A(5)=16380$ comes from $(72,429,435)$ and $(140,225,265)$ in our
construction and also from $(39,760,761)$.
Jandhyala \cite[\S7]{j} asks whether $R(A)=2$ infinitely often and whether
an algebraic family gives infinitely many triple representations.
Both questions remain open. For our quintic we rule out a third
polynomial family in $h$ and determine exactly when a particular choice
of a third inradius works.

We call $h$ \emph{admissible} if $h$ is an integer, $h\ge3$ and
$h\not\equiv2\pmod4$. Among the 510 admissible parameters with
$A(h)\le10^{15}$, the census in \cite{data} gives 496 double and 14
triple representations. Section~\ref{sec:census} compares these data with
our formula for a third inradius.

\newpage
\section{Two factorizations}\label{sec:two}

For a right triangle put $r=(a+b-c)/2$, $x=c-b$ and $y=c-a$.
Here $r$ is the inradius and $x,y$ are positive. In the integer case
$r$ is integral since $a+b\equiv a^2+b^2=c^2\equiv c\pmod2$.
Following the factorization used in \cite[\S7]{j}, we have
\begin{equation}\label{eq:xy}
 xy=2r^2,\qquad (a,b,c)=(2r+x,\,2r+y,\,2r+x+y).
\end{equation}
Indeed, substituting the displayed sides into $a^2+b^2-c^2$ gives
$4r^2-2xy$. The semiperimeter $s$ is $3r+x+y$ and the area is $rs$.
Thus the value is
\begin{equation}\label{eq:sum}
 A=(r+2)(3r+x+y).
\end{equation}
Conversely, any positive integer solution of \eqref{eq:xy} gives a right
triangle. For fixed $A$ and $r$, the product $xy$ and sum $x+y$ are fixed,
so there is at most one triangle up to exchange of the legs.

This gives a finite test for $R(A)$. For each divisor $d>2$ of $A$, set
$r=d-2$ and $s=A/d$. Count $d$ if $s-3r>0$ and $(s-3r)^2-8r^2$ is a
nonnegative square. The square root has the same parity as $s-3r$, so these
conditions are equivalent to the quadratic with root sum $s-3r$ and root
product $2r^2$ having positive integer roots.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
One way to make $xy=2r^2$ hold is to put $r=xw$ and $y=2xw^2$.
Then $s=x(1+w)(1+2w)$. Taking both $x$ and $w$ linear makes $s$
cubic and $r+2$ quadratic. The two choices
\[
  (x,w)=\left(h+1,\frac{3h-4}{2}\right)
    \quad\text{and}\quad
  (x,w)=\left(8h,\frac{3h-5}{8}\right)
\]
distribute the five factors of \eqref{eq:A} differently. They give
\begin{equation}\label{eq:table}
\renewcommand{\arraystretch}{1.42}
\begin{array}{c|ccc}
 i & r_i & x_i & y_i\\ \hline
 1 & (h+1)(3h-4)/2 & h+1 & (h+1)(3h-4)^2/2\\
 2 & h(3h-5) & 8h & h(3h-5)^2/4
\end{array}
\end{equation}
and hence
\[
\begin{aligned}
 r_1+2&=h(3h-1)/2,       &s_1&=3(h-1)(h+1)(3h-2)/2,\\
 r_2+2&=(h-1)(3h-2),     &s_2&=3h(h+1)(3h-1)/4.
\end{aligned}
\]
Both products are $A(h)$. All entries in \eqref{eq:table} are positive.
In the first row either $h+1$ or $3h-4$ is even. In the second row
$3h-5$ is even for odd $h$, and $4\mid h$ for admissible even $h$.
The inradii differ since $2(r_2-r_1)=3h(h-3)+4$.

The five factors of $A(h)$ are positive and strictly increasing for $h\ge3$.
Also $(h-1)(h+1)<h^2$ and $(3h-1)(3h-2)<9h^2$, so $4A(h)<27h^5$.
For $0\le j<N$ take $h=4j+3,4j+4,4j+5$. These $3N$ parameters are at most
$4N+1$ and give distinct values at most $X$ under the stated hypothesis.
The final estimate follows by taking $N=\lfloor ((4X/27)^{1/5}-1)/4\rfloor$
for $X$ sufficiently large.
\end{proof}

\subsection*{Comparison with the earlier construction}
Even varying the seed triangle in \cite[Proposition 1]{j} gives at most
$O(X^{1/10}\log X)$ outputs up to $X$. Indeed, a seed of area $D\ge6$
and semiperimeter $C$ gives
\[
 (D+C)(D-1)(D-2)\big((D+C)(D-3)+2\big)\gg D^5 .
\]
Thus $D\ll X^{1/5}$. Since $C\le D$, the seed has area plus perimeter
at most $3D$. By \cite[Theorem 1]{j}, the number of triangles with
area plus perimeter at most $Y$ is $O(\sqrt Y\log Y)$. Taking
$Y$ a sufficiently large constant times $X^{1/5}$ gives the assertion.

\newpage
\section{Polynomial representations of the quintic}

Set $z=3h$ and $F(z)=(z+3)z(z-1)(z-2)(z-3)=36A(z/3)$.
We call $(r,x,y)\in\Q[z]^3$ a polynomial representation if the three
leading coefficients are positive and
\begin{equation}\label{eq:pol}
 xy=2r^2,\qquad F=36(r+2)(3r+x+y).
\end{equation}
These conditions also capture polynomial side lengths that give triangles
at infinitely many positive integers $h$. Indeed, the equations hold
identically if they hold at infinitely many points, and the inradius and
the two differences $c-b,c-a$ are positive along that unbounded set.

\begin{theorem}\label{thm:rigid}
Up to interchanging $x$ and $y$, all polynomial representations of $F$
are the two rows of \eqref{eq:table} with $h=z/3$.
\end{theorem}

\begin{proof}
Order the factors so that $\deg x\le\deg y$, and put $e=\deg x$ and
$f=\deg r$. Then $0\le e\le f$ by $xy=2r^2$. Multiplying the second
equation in \eqref{eq:pol} by $x$ gives
\[
 xF=36(r+2)(r+x)(2r+x).
\]
Each factor on the right has degree $f$ because the leading coefficients
are positive. Thus $5+e=3f$, forcing $f=2$, $e=1$ and $\deg y=3$.

Write $x=m(z-a)$ with $m>0$. Since $r(a)=0$, write
$r=p(z-a)(z-d)$ with $p>0$. Now $w=r/x=p(z-d)/m$ is linear. Put
\[
 b=d-\frac{m}{2p},\qquad c=d-\frac{m}{p},\qquad K=\frac{72p^3}{m}.
\]
The roots of $1+2w$ and $1+w$ are $b$ and $c$, respectively, and $d=2b-c$.
Using $3r+x+y=x(1+w)(1+2w)$ gives
\begin{equation}\label{eq:fact}
 F(z)=K(z-a)(z-b)(z-c)\big((z-a)(z-2b+c)+2/p\big).
\end{equation}
The leading coefficient of $F$ is $1$ and its coefficient of $z^4$ is
$-3$. Comparing these with \eqref{eq:fact} and using the definitions gives
\[
 K=1,\qquad 2a+3b=3,\qquad b-c=\frac{m}{2p}=36p^2.
\]
Here $a,b,c$ are distinct elements of $\{-3,0,1,2,3\}$.
The linear relation leaves $(a,b)=(-3,3)$ or $(0,1)$.

For $(a,b)=(-3,3)$, we have $c\in\{0,1,2\}$.
Since $3-c=(6p)^2$ is a rational square, $c=2$ and $p=1/6$.
For $(a,b)=(0,1)$, the condition $c<b$ gives $c=-3$ and $p=1/3$.
Recovering $d=2b-c$, $m=72p^3$ and $y=2xw^2$ yields precisely
\eqref{eq:table}. The preceding construction verifies both identities.
\end{proof}

\section{A third inradius}

The two largest linear factors of \eqref{eq:A} occur in different
expressions for $r_i+2$. Pairing them instead gives
\begin{equation}\label{eq:third}
 r+2=(3h-1)(3h-2),\qquad r=9h(h-1),\qquad s=\tfrac34 h(h-1)(h+1).
\end{equation}
This $r$ exceeds $r_2$ since $r-r_2=2h(3h-2)$.

\begin{proposition}\label{prop:eight}
For an admissible $h$, a triangle with value $A(h)$ and the inradius
in \eqref{eq:third} exists if and only if
\[
 h\in\{69,71,76,79,89,111,181,324\}.
\]
In each case $R(A(h))\ge3$.
\end{proposition}

\begin{proof}
By \eqref{eq:third}, $s/r=(h+1)/12$. Hence
\[
 \frac{12(x+y)}r=h-35,\qquad
 \left(\frac{12(y-x)}r\right)^2=(h-35)^2-1152.
\]
A rational number whose square is integral is an integer. Order $x\le y$,
put $k=h-35$ and $v=12(y-x)/r$, and factor
$(k-v)(k+v)=1152$. Both factors are positive and have the same parity,
so both are even. Writing $k-v=2u$ gives
\[
 u\mid288,\qquad 1\le u\le\sqrt{288},\qquad h=35+u+288/u.
\]
The possible $u$ are $1,2,3,4,6,8,9,12,16$. The choice $u=3$ gives
$h=134$, which is inadmissible. For each remaining $u$, the numbers
$x=ru/12$ and $y=24r/u$ are integers by substitution. They satisfy
$xy=2r^2$ and $3r+x+y=s$. The three distinct inradii give three triangles.
\end{proof}

\section{Comparison with the census}\label{sec:census}

Jandhyala's census \cite{data} lists 98 values with three representations
up to $10^{15}$ and reports none with four. In our family the cutoff lies
between the consecutive admissible parameters $681$ and $683$. Matching
the 510 values of \eqref{eq:A} to the census gives the following 14
matches. Each pair lists $h$ and the inradius of the triangle outside
\eqref{eq:table}.
\[
\renewcommand{\arraystretch}{1.14}
\begin{array}{r@{\quad}r@{\qquad}r@{\quad}r@{\qquad\qquad}r@{\quad}r}
\multicolumn{4}{c}{\text{Inradius }9h(h-1)} &
\multicolumn{2}{c}{\text{Other inradii}}\\
\cline{1-4}\cline{5-6}
h&r &h&r &h&r\\ \hline
69&42\,228 &89 &70\,488   &5   &19\\
71&44\,730 &111&109\,890  &27  &2\,842\\
76&51\,300 &181&293\,220  &104 &95\,788\\
79&55\,458 &324&941\,868  &128 &145\,540\\
&&&&283&1\,326\,136\\
&&&&657&11\,792\,418
\end{array}
\]
All eight examples of Proposition~\ref{prop:eight} thus occur in the
earlier data. The new assertion is that these eight exhaust \eqref{eq:third}.
The other six values have a different third inradius.

We independently checked all 510 values using the divisor test in
Section~\ref{sec:two}. It gave the same 14 triples and 496 doubles.

\section*{Formal verification and AI use}
\small
The file \texttt{TriangleSums.lean} uses Lean 4.34.1 and Mathlib.
With $n=h-3$, the theorems \texttt{pair} and \texttt{many} prove the
construction and the finite counting inequality. The theorem
\texttt{classification} verifies Theorem~\ref{thm:rigid} in both directions,
using finite differences for the two highest coefficients and evaluation
at $z=4$ to check the remaining root choices.
The theorems \texttt{third\_radius} and \texttt{three} prove
Proposition~\ref{prop:eight}. These results depend only on the standard axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The comparisons with \cite[Proposition 1]{j} and the census are separate
from the Lean proofs.

GPT-6.3 Astra is used to assist in this project, including selecting this question, developing the argument,
searching for the cuts, writing the verification code and drafting the text.

\end{document}